\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype, orcidlink}
\usepackage[margin=29mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,hyperref}
\definecolor{link}{HTML}{174B67}
\hypersetup{colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
pdftitle={Equivariant maps from class groups of elliptic division fields},
pdfauthor={See Hai Ong},pdfsubject={Number theory},
pdfkeywords={elliptic curves, class groups, division fields, Selmer groups}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Hom}{\operatorname{Hom}}
\newtheorem{thm}{Theorem}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\begin{document}
\begin{center}
{\LARGE\bfseries Equivariant maps from class groups\\[4pt]
of elliptic division fields\par}
\medskip
{\large See Hai Ong \orcidlink{0009-0006-9489-7286}\par}
\smallskip
{\small Department of Mathematics, National University of Singapore\\
\href{mailto:seehai@u.nus.edu}{\texttt{seehai@u.nus.edu}}\par}
\medskip
30 December 2026
\end{center}

\begin{abstract}
Fix an odd prime $p$. For an elliptic curve $E/\Q$, let $E[p]$ denote the $p$-torsion subgroup of $E(\overline{\Q})$. Let
$K=\Q(E[p])$ be the field generated by \(E[p]\), and $G=\Gal(K/\Q)$. We prove that the dimension of
$\Hom_G(\Cl(K)/p\Cl(K),E[p])$ tends to infinity in probability as
$E$ varies over integral Weierstrass equations ordered by height.
In particular, the density in the first question of Ray and Weston (see \cite{RW})
is one. The proof counts primes of split multiplicative reduction
at which adjoining $E[p]$ absorbs the ramification of every
$E[p]$-valued cocycle. It follows that the $p$-class field tower
of $K$ is infinite for a set of equations of density one.
\end{abstract}

\noindent{\small\textit{2020 Mathematics Subject Classification.}
11G05, 11R29, 11R34.\par}

\section{Introduction}
The $p$-torsion of an elliptic curve $E/\Q$ determines a number
field $K=\Q(E[p])$. Its Galois group $G$ acts both on $E[p]$ and on
the ideal class group $\Cl(K)$. How often does $\Cl(K)$ admit a
nonzero $G$-equivariant map to $E[p]$?
This is the first question of Ray and Weston \cite{RW}. Write
\[
 V=E[p],\qquad
 D_p(E)=\dim_{\F_p}\Hom_G\bigl(\Cl(K)/p\Cl(K),V\bigr).
\]
When $V$ is irreducible, each nonzero map is surjective. We impose
no hypothesis on the image of the Galois representation.

For $X>1$, let $\mathcal W(X)$ consist of the nonsingular equations
\[
 y^2+a_1xy+a_3y=x^3+a_2x^2+a_4x+a_6,\qquad
 a_i\in\Z,\quad |a_i|<X^i\quad(i=1,2,3,4,6).
\]
We give these equations equal weight, as in \cite[(3.1)]{RW}. Two
tuples defining isomorphic curves are counted separately.

\begin{thm}\label{thm:main}
For every fixed odd prime $p$ and every fixed integer $d\ge1$,
\[
 \lim_{X\to\infty}
 \frac{\#\{E\in\mathcal W(X):D_p(E)\ge d\}}{\#\mathcal W(X)}=1 .
\]
\end{thm}

Prasad and Shekhar \cite[Theorem~3.1]{PS} bound $D_p(E)$ from
below in terms of the $p$-Selmer group under local and Galois
hypotheses. Ray and Weston \cite[Theorem~4.4]{RW} use this bound
to obtain a conditional lower density for nonvanishing, assuming Delaunay's conjecture \cite{D}. Our proof of Theorem $1$ avoids assuming anything about \(\mathrm{Sha}(E/\Q)[p^\infty]\), as it does not go through \(\mathrm{Sel}_p(E/\Q)\) at all.

We shall allow arbitrary local classes at certain primes of
multiplicative reduction. Each such prime contributes one to a
global dimension count. The point is that these extra classes
become unramified over $K$.
\newpage
\section{A lower bound for a single curve}
Let $\Delta_{\min}$ be the minimal discriminant of $E$. Write $T(E)$
for the set of primes $\ell\ge5$ such that
\[
 \ell\equiv 1\pmod p,\qquad v_\ell(\Delta_{\min})=1,\qquad
 E\text{ has split multiplicative reduction at }\ell .
\]
For a comparison with local conditions at higher division levels,
see Pineda Montoya \cite[Theorem~8.2]{PM}.

\begin{prop}\label{prop:bound}
For every elliptic curve $E/\Q$ we have $D_p(E)\ge \#T(E)-2$.
\end{prop}

\begin{proof}
Put $k=\#T(E)$. For $\ell\in T(E)$ choose a Tate parameter $u$.
Since $v_\ell(u)=1$ and $\Q_\ell$ contains $\mu_p$, the classes of
$\zeta_p$ and $u^{1/p}$ give a basis of $V$ in which inertia acts
through the full upper unitriangular group of degree two
\cite[Ch.~V]{S}. Indeed, $X^p-u$ is Eisenstein.

We first check that an arbitrary cocycle $z$ with values in $V$
becomes unramified at $\ell$ over $K$. Write $\rho$ for the action
on $V$ and consider the representation
\[
 \sigma\longmapsto
 \begin{pmatrix}\rho(\sigma)&z(\sigma)\\0&1\end{pmatrix}.
\]
In the Tate basis, its inertia image lies in the upper unitriangular
group of degree three over $\F_p$. This group has exponent $p$,
since $(1+N)^p=1+N^p=1$ for $N^3=0$ and $p\ge3$. The inertia
image is cyclic, because wild inertia is pro-$\ell$ and tame
inertia is procyclic. Its projection onto the upper left block
already has order $p$, so the projection is injective. Thus, $z$
vanishes on $I_\ell\cap G_K$, where $I_\ell$ is inertia and
$G_K=\Gal(\overline{\Q}/K)$.

Now let $C\subset H^1(\Q,V)$ be the Selmer group with full local
condition $L_\ell=H^1(\Q_\ell,V)$ at $\ell\in T(E)$ and the
unramified condition at every other finite prime, including $p$.
Take $L_\infty=0$. Let $C^\perp$ denote the group for the orthogonal
local conditions under local Tate duality. The Weil pairing
identifies $V$ with its Cartier dual, so the global invariant terms
in the Greenberg--Wiles formula \cite[Theorem~2]{W} cancel. Hence
\[
 \dim C-\dim C^\perp
    =\sum_v\bigl(\dim L_v-\dim H^0(\Q_v,V)\bigr),
\]
with dimensions over $\F_p$. At an unselected finite prime $v$,
inflation--restriction identifies $L_v$ with the cokernel of
$\mathrm{Frob}_v-1$ on $V^{I_v}$. Its kernel is $H^0(\Q_v,V)$,
so the summand is zero. At infinity, complex conjugation has
eigenvalues $1,-1$, giving $-1$. At $\ell\in T(E)$, the fixed space is the line $\mu_p$. Local duality and the local Euler
characteristic formula give $\dim H^1(\Q_\ell,V)=2$ since
$\ell\ne p$. Thus, $\dim C\ge k-1$.

Restriction to $G_K$ turns a cocycle representing a class in $C$ into a
homomorphism. It is unramified at the selected primes by the
inertia calculation above, and elsewhere because a coboundary
vanishes on inertia over $K$. The cocycle identity gives
$G$-equivariance. By class field theory we obtain a map
\[
 C\longrightarrow\Hom_G\bigl(\Cl(K)/p\Cl(K),V\bigr).
\]
By inflation--restriction the kernel has dimension at most $\dim H^1(G,V)$. Restriction to a
Sylow $p$-subgroup $P$ is injective on this last group by
restriction--corestriction. Since $p$ divides $|\mathrm{GL}_2(\F_p)|$
only once, a nontrivial $P$ is generated by a transvection $\tau$.
Evaluation at $\tau$ embeds $H^1(P,V)$ into $V/(\tau-1)V$, which
has dimension one. Thus restriction loses at most one dimension,
proving the bound.
\end{proof}

\newpage
\section{Counting equations}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $\ell\ge5$ with $\ell\equiv1\pmod p$. Once $a_1,a_2,a_3$ are
fixed modulo $\ell^2$, completing the square and translating $x$
send $(a_4,a_6)$ bijectively to the coefficients $(A,B)$ of
$y^2=x^3+Ax+B$ modulo $\ell^2$. A node with double root $t\ne0$
corresponds to
\[
            (A,B)=(-3t^2,2t^3)\pmod\ell .
\]
The tangent slopes square to $3t$, so precisely $(\ell-1)/2$ choices
give a split node. For each such node, exactly $\ell$ of the $\ell^2$ lifts
satisfy $4A^3+27B^2\equiv0\pmod{\ell^2}$, since $54B\ne0\bmod\ell$.
The other lifts have discriminant valuation one and are minimal.
Thus, the probability of this sufficient condition is
$\alpha_\ell=(\ell-1)^2/(2\ell^3)$.

For any fixed finite set $T$ of these primes, the conditions become
independent as $X\to\infty$ by the Chinese remainder theorem.
Singular equations have density zero, since fixing the first four
coefficients leaves at most two choices of $a_6$ with zero discriminant. Let $N_T$ count the conditions met by the sampled equation. If $D_p(E)<d$, Proposition~\ref{prop:bound} gives
$N_T\le\#T(E)\le d+1$. Hence
\[
 \limsup_{X\to\infty}\Pr\bigl(D_p(E)<d\bigr)
 \le 2^{d+1}\lim_{X\to\infty}\mathbb E(2^{-N_T})
 =2^{d+1}\prod_{\ell\in T}(1-\alpha_\ell/2).
\]
By Dirichlet's theorem on primes in arithmetic progressions, $\sum_{\ell\equiv1\bmod p}1/\ell$ diverges.
Since $\alpha_\ell\sim 1/(2\ell)$, the sum of the $\alpha_\ell$ diverges too. We may therefore make the product as
small as we please by enlarging $T$.
\end{proof}

\begin{cor}
For a fixed odd prime $p$, the proportion of $E\in\mathcal W(X)$
for which $\Q(E[p])$ has an infinite $p$-class field tower tends to one.
\end{cor}
\begin{proof}
Let $r_p(K)=\dim_{\F_p}\Cl(K)/p\Cl(K)$. Forgetting equivariance
gives $D_p(E)\le 2r_p(K)$. The number $\nu(K)$ of archimedean places
of $K$ is at most $[K:\Q]\le|\mathrm{GL}_2(\F_p)|$. By the
Golod--Shafarevich criterion \cite[Corollary~10.4]{Er}, it suffices
that $r_p(K)>2+2\sqrt{\nu(K)+1}$. Theorem~\ref{thm:main} applies
with any integer $d>4+4\sqrt{|\mathrm{GL}_2(\F_p)|+1}$.
\end{proof}

\medskip
\noindent\textbf{Methodology.}
ChatGPT Astra 6.3 was used to develop the argument and write the manuscript.

\end{document}